\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\setlist{nosep}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Bclass}{\mathcal{B}}

\title{An Explicit Construction of Bounded Clusters of Practical Numbers}
\author{Sai Teja Somu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $P_n$ denote the $n$-th practical number. We prove that for every fixed integer $k\geq 1$,
\[
  \liminf_{n\to\infty}(P_{n+k}-P_n)<\infty.
\]
More precisely, define
\[
  c_0=0,\qquad c_{j+1}=4\cdot 3^{c_j}\quad(j\geq 0).
\]
Then infinitely many intervals of length $c_k$ contain at least $k+1$ practical numbers.
\end{abstract}

\section{Introduction}

A positive integer $n$ is \emph{practical} if every integer $r$ with $1\leq r\leq n$ is a sum of distinct positive divisors of $n$. Stewart~\cite{Stewart} and Sierpi\'nski~\cite{Sierpinski} independently characterized these integers by inequalities relating each prime factor to the sum of the divisors of the preceding prime-power factors.

Practical numbers share several distributional and additive features with prime numbers. If $Q(x)$ counts the practical numbers not exceeding $x$, then Weingartner~\cite{Weingartner} proved that $Q(x)\sim Cx/\log x$ for a positive constant $C$. Melfi's survey~\cite[Sections~3--4]{MelfiSurvey} describes some parallels: every even positive integer is a sum of two practical numbers, and there are infinitely many triples $m-2,m,m+2$ consisting entirely of practical numbers. For other results concerning additive representations involving practical numbers, see Somu, Li and Kukla~\cite{SomuLiKukla} and Somu and Tran~\cite{SomuTran}. Melfi's result on triples suggests asking how many practical numbers can occur together in an interval of fixed length.

For primes, Zhang~\cite{Zhang} proved that the gaps between consecutive primes are bounded infinitely often. Maynard~\cite{Maynard} established the more general statement that, if $p_n$ denotes the $n$-th prime, then for every fixed integer $k\geq1$,
\[
  \liminf_{n\to\infty}(p_{n+k}-p_n)<\infty.
\]
Equivalently, for each prescribed number of primes, there is a fixed interval length for which infinitely many intervals contain at least that many primes.

We prove the corresponding bounded-cluster statement for practical numbers by an explicit elementary construction. Writing $P_n$ for the $n$-th practical number, our result is as follows.

\begin{theorem}\label{thm:main}
Define
\[
  c_0=0,
  \qquad
  c_{j+1}=4\cdot 3^{c_j}\quad(j\geq 0).
\]
For every integer $r\geq 1$, infinitely many intervals of length $c_{r-1}$ contain at least $r$ distinct practical numbers. Consequently, for every $k\geq 1$,
\[
  \liminf_{n\to\infty}(P_{n+k}-P_n)\leq c_k<\infty.
\]
\end{theorem}

The constants grow rapidly. The first two nonzero values are $c_1=4$ and $c_2=324$. The construction produces, for each prescribed cluster size, one fixed set of offsets whose translates consist entirely of practical numbers infinitely often.

\section{Lemmas}\label{sec:lemmas}

Write $\sigma(n)=\sum_{d\mid n}d$ for the sum of the positive divisors of $n$. We use the characterization of practical numbers due to Stewart~\cite{Stewart} and Sierpi\'nski~\cite{Sierpinski}.

\begin{theorem}[Stewart--Sierpi\'nski]\label{thm:ss}
Let
\[
  n=p_1^{a_1}\cdots p_s^{a_s}>1,
  \qquad
  p_1<p_2<\cdots<p_s,
\]
be the prime factorization of $n$. Then $n$ is practical if and only if
\[
  p_j\leq \sigma\!\left(\prod_{i<j}p_i^{a_i}\right)+1
  \qquad(1\leq j\leq s).
\]
\end{theorem}

For our construction, we impose the stronger requirement that each odd prime factor be at most the product of the prime powers preceding it in the factorization.

\begin{definition}\label{def:B}
Let $\Bclass$ consist of $1$ and all integers $n>1$ with prime factorization
\[
  n=2^{a_0}q_1^{a_1}\cdots q_s^{a_s},
  \qquad
  a_0,a_1,\ldots,a_s\geq1,
  \qquad
  3\leq q_1<\cdots<q_s,
\]
where $s\geq0$ and
\[
  q_j\leq 2^{a_0}\prod_{i<j}q_i^{a_i}
  \qquad(1\leq j\leq s).
\]
\end{definition}

Every element of $\Bclass$ is practical. Indeed, if $n\in\Bclass$ and $n>1$, then its least prime factor is $2$. For each odd prime $q_j$ dividing $n$, let $M$ be the product of the preceding prime powers. By definition of $\Bclass$, we have $q_j\leq M\leq\sigma(M)+1$, as required by Theorem~\ref{thm:ss}.

We shall use two properties of $\Bclass$. The first allows us to multiply an element of $\Bclass$ by an integer whose prime factors are sufficiently small.

\begin{lemma}\label{lem:B-absorption}
Let $N\in\Bclass$, and let $q$ be prime with $q\leq N$. Then $Nq\in\Bclass$. More generally, if every prime divisor of a positive integer $R$ is at most $N$, then $NR\in\Bclass$. In particular, $NR\in\Bclass$ for every integer $R$ with $1\leq R\leq N$.
\end{lemma}

\begin{proof}
Let $\ell$ be any odd prime divisor of $NR$. If $N$ has a prime divisor $p\geq \ell$, take the least such $p$. Then the product of the prime powers preceding $\ell$ in $NR$ is at least the corresponding product preceding $p$ in $N$, hence at least $p\geq \ell$. Otherwise, all prime powers of $N$ precede $\ell$, and $\ell\mid R$ gives $\ell\leq N$. Thus $NR\in\Bclass$.
\end{proof}

The second property concerns the divisors of an even integer $M\in\Bclass$. We can order them so that the totient of each divisor after the first is at most the sum of the totients of the preceding divisors. Write $\varphi$ for Euler's totient function and recall the identity
\begin{equation}
  \sum_{d\mid n}\varphi(d)=n.
  \label{eq:totient-sum}
\end{equation}

\begin{lemma}\label{lem:strong-order}
Let $M\in\Bclass$ be even, and let $t=\tau(M)$ be the number of positive divisors of $M$. These divisors can be ordered as $d_1=1,d_2=2,\ldots,d_t$ so that
\[
  \varphi(d_{j+1})\leq\sum_{i=1}^j\varphi(d_i)
  \qquad(1\leq j<t).
\]
\end{lemma}

\begin{proof}
Order the divisors lexicographically by their exponent vectors, reading the primes from largest to smallest: at the largest prime where two exponents differ, the smaller exponent comes first. The order therefore begins with the powers of $2$, starting with $1$ and $2$.

For any divisor $d>1$, let $p$ be its least prime factor and write $d=p^a b$ with $p\nmid b$. Let $m$ be the product of the prime powers in $M$ with primes smaller than $p$. Then $m\geq p-1$ by Definition~\ref{def:B} if $p$ is odd, and $m=1$ if $p=2$.

Every $be$ with $e\mid mp^{a-1}$ precedes $d$, since the exponents above $p$ agree and the exponent of $p$ is smaller. As $\gcd(b,mp)=1$, multiplicativity and \eqref{eq:totient-sum} give
\[
  \sum_{e\mid mp^{a-1}}\varphi(be)
  =\varphi(b)mp^{a-1}
  \geq\varphi(b)(p-1)p^{a-1}
  =\varphi(d).\qedhere
\]
\end{proof}

We next estimate the size of the cyclotomic factors of $3^n-1$. Let $\Phi_n(X)$ denote the $n$-th cyclotomic polynomial, and let $\mu$ denote the M\"obius function.

\begin{lemma}\label{lem:cyclotomic-identities}
For every positive integer $n$,
\begin{equation}
  X^n-1=\prod_{d\mid n}\Phi_d(X).
  \label{eq:cyclo-factor}
\end{equation}
For every real $x>1$,
\begin{equation}
  \Phi_n(x)=\prod_{d\mid n}(x^d-1)^{\mu(n/d)}.
  \label{eq:cyclo-inversion}
\end{equation}
Also,
\begin{equation}
  \varphi(n)=\sum_{d\mid n}\mu(n/d)d.
  \label{eq:phi-mobius}
\end{equation}
\end{lemma}

\begin{proof}
See Brent~\cite[eqs.~(2)--(3)]{BrentCyclotomic} for \eqref{eq:cyclo-factor} and \eqref{eq:cyclo-inversion}, and the NIST Digital Library of Mathematical Functions~\cite[eq.~(27.5.4)]{DLMF} for \eqref{eq:phi-mobius}.
\end{proof}

\begin{lemma}\label{lem:cyclotomic-bound}
For every positive integer $n$,
\begin{equation}
  3^{\varphi(n)-1}<\Phi_n(3)<3^{\varphi(n)+1}.
  \label{eq:cyclo-bound}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:cyclotomic-identities},
\[
  R:=\frac{\Phi_n(3)}{3^{\varphi(n)}}
  =\prod_{d\mid n}(1-3^{-d})^{\mu(n/d)}.
\]
Since $\mu(n/d)\in\{-1,0,1\}$, both $R$ and $R^{-1}$ are at least
\[
  \prod_{d\mid n}(1-3^{-d})
  \geq 1-\sum_{d\mid n}3^{-d}
  >1-\sum_{d=1}^{\infty}3^{-d}=\frac12,
\]
where the product inequality follows by induction. Thus $\frac12<R<2$, which implies \eqref{eq:cyclo-bound}.
\end{proof}

We now use these estimates to prove that $\Bclass$ is closed under the map
\begin{equation}
  E(m)=4(3^m-1)
  \qquad(m\geq1).
\end{equation}
Our use of cyclotomic factorizations is related to Sanna's work on practical numbers in Lucas sequences~\cite{SannaLucas}. We first consider the effect of multiplying the exponent by an odd prime.

\begin{lemma}\label{lem:odd-lifting}
Let $M\in\Bclass$ be even. Let $p\nmid M$ be an odd prime satisfying $p\leq M$, and let $v\geq1$. If
\[
  E(Mp^{v-1})\in\Bclass,
\]
then
\[
  E(Mp^v)\in\Bclass.
\]
\end{lemma}

\begin{proof}
Put $N=Mp^{v-1}$ and order the divisors $d_1,\ldots,d_t$ of $M$ as in Lemma~\ref{lem:strong-order}. Since $p\nmid M$, the divisors of $Mp^v$ that do not divide $N$ are precisely the $p^vd_i$. Thus \eqref{eq:cyclo-factor} gives
\[
  E(Mp^v)=E(N)\prod_{i=1}^t Q_i,
  \qquad Q_i=\Phi_{p^vd_i}(3).
\]
By hypothesis $E(N)\in\Bclass$, so by Lemma~\ref{lem:B-absorption} it suffices to show that each $Q_j$ is at most $E(N)\prod_{i<j}Q_i$.

Write $c=\varphi(p^v)$. Since $\varphi(p^vd_i)=c\varphi(d_i)$, Lemma~\ref{lem:cyclotomic-bound} gives
\[
  3^{c\varphi(d_i)-1}<Q_i<3^{c\varphi(d_i)+1}.
\]
For $d_1=1$ we have $Q_1<3^{c+1}\leq 3^N<E(N)$, since
$c+1=p^{v-1}(p-1)+1\leq p^v\leq N$.
For $2\leq j\leq t$, Lemma~\ref{lem:strong-order} and the same bounds give
\[
  Q_j<3^{1+c\varphi(d_j)}
  \leq 3\prod_{i<j}3^{c\varphi(d_i)}
  <3^j\prod_{i<j}Q_i.
\]
Since $j\leq t=\tau(M)\leq M\leq N$, we have $3^j\leq 3^N<E(N)$, as required.
\end{proof}

\begin{lemma}\label{lem:E-closure}
For every $m\in\Bclass$,
\[
  E(m)=4(3^m-1)\in\Bclass.
\]
\end{lemma}

\begin{proof}
We induct on $m$. The base case is $E(1)=8\in\Bclass$. For $m>1$, let $p$ be the largest prime factor of $m$. Removing one copy of $p$ leaves $m/p\in\Bclass$ by Definition~\ref{def:B}, so $E(m/p)\in\Bclass$ by induction.

If $p=2$, put $u=m/2$. Since
\[
  E(m)=E(u)(3^u+1)
  \qquad\text{and}\qquad
  3^u+1\leq 4(3^u-1)=E(u),
\]
Lemma~\ref{lem:B-absorption} gives $E(m)\in\Bclass$.

If $p$ is odd, write $m=Mp^v$ with $p\nmid M$. By Definition~\ref{def:B}, $M$ is even, $M\in\Bclass$ and $p\leq M$. Since $E(Mp^{v-1})=E(m/p)\in\Bclass$, Lemma~\ref{lem:odd-lifting} gives $E(m)\in\Bclass$.
\end{proof}

\section{Proof of Theorem~\ref*{thm:main}}\label{sec:proof}

Since $c_0<c_1$ and $x\mapsto 4\cdot3^x$ is strictly increasing, so is $(c_n)$. We claim that $c_n-c_i\in\Bclass$ whenever $n>i$.

We induct on $i$. For $i=0$, the claim follows from $c_n=4\cdot3^{c_{n-1}}$ and $3\leq4$. Suppose it holds for $i$. For every $n>i$, we have
\[
  c_{n+1}-c_{i+1}
  =4\cdot3^{c_i}\bigl(3^{c_n-c_i}-1\bigr)
  =3^{c_i}E(c_n-c_i).
\]
By the induction hypothesis and Lemma~\ref{lem:E-closure}, $E(c_n-c_i)\in\Bclass$. Since $E(c_n-c_i)\geq8$, Lemma~\ref{lem:B-absorption} allows multiplication by $3^{c_i}$. This proves the claim.

Fix $r\geq1$. For every $n\geq r$, the interval $[c_n-c_{r-1},c_n]$ contains the $r$ distinct practical numbers $c_n-c_i$ with $0\leq i<r$.
These intervals have length $c_{r-1}$ and their left endpoints tend to infinity.

Taking $r=k+1$ and writing $c_n-c_k=P_j$, we have $P_{j+k}\leq c_n$, so $P_{j+k}-P_j\leq c_k$. Since $j\to\infty$ as $n\to\infty$, the asserted liminf bound follows.\qed

\paragraph*{AI Disclosure and Author Contribution.}

OpenAI's GPT-5.5 Pro was used extensively to generate the mathematical proof presented in this paper. The author's contribution consisted of auditing the proof and assessing the validity of the mathematical arguments. The author assumes full responsibility for the mathematical content of the paper.


\begin{thebibliography}{99}

\bibitem{BrentCyclotomic}
R. P. Brent,
\emph{On computing factors of cyclotomic polynomials},
Math. Comp. \textbf{61} (1993), no.~203, 131--149.
\href{https://maths-people.anu.edu.au/~brent/pd/rpb135.pdf}{Author's preprint}.

\bibitem{DLMF}
NIST,
\emph{Digital Library of Mathematical Functions},
Section~27.5, Inversion Formulas.
\url{https://dlmf.nist.gov/27.5} (accessed 18 December 2026).

\bibitem{Maynard}
J. Maynard,
\emph{Small gaps between primes},
Ann. of Math. (2) \textbf{181} (2015), no.~1, 383--413.
\href{https://doi.org/10.4007/annals.2015.181.1.7}{doi:10.4007/annals.2015.181.1.7}.

\bibitem{MelfiSurvey}
G. Melfi,
\emph{A survey on practical numbers},
Rend. Sem. Mat. Univ. Politec. Torino \textbf{53} (1995), no.~4, 347--359.

\bibitem{SannaLucas}
C. Sanna,
\emph{Practical numbers in Lucas sequences},
Quaest. Math. \textbf{42} (2019), no.~7, 977--983.
\href{https://doi.org/10.2989/16073606.2018.1502697}{doi:10.2989/16073606.2018.1502697}.

\bibitem{Sierpinski}
W. Sierpi\'nski,
\emph{Sur une propri\'et\'e des nombres naturels},
Ann. Mat. Pura Appl. (4) \textbf{39} (1955), 69--74.

\bibitem{SomuLiKukla}
S. T. Somu, T. H. S. Li and A. Kukla,
\emph{On some results on practical numbers},
Integers \textbf{23} (2023), Article~A68.
\href{https://doi.org/10.5281/zenodo.8349076}{doi:10.5281/zenodo.8349076}.

\bibitem{SomuTran}
S. T. Somu and D. V. K. Tran,
\emph{On sums of practical numbers and polygonal numbers},
J. Integer Seq. \textbf{27} (2024), \href{https://cs.uwaterloo.ca/journals/JIS/VOL27/Somu/somu5.html}{Article~24.5.1}.

\bibitem{Stewart}
B. M. Stewart,
\emph{Sums of distinct divisors},
Amer. J. Math. \textbf{76} (1954), 779--785.

\bibitem{Weingartner}
A. Weingartner,
\emph{Practical numbers and the distribution of divisors},
Q. J. Math. \textbf{66} (2015), no.~2, 743--758.
\href{https://doi.org/10.1093/qmath/hav006}{doi:10.1093/qmath/hav006}.

\bibitem{Zhang}
Y. Zhang,
\emph{Bounded gaps between primes},
Ann. of Math. (2) \textbf{179} (2014), no.~3, 1121--1174.
\href{https://doi.org/10.4007/annals.2014.179.3.7}{doi:10.4007/annals.2014.179.3.7}.

\end{thebibliography}
\end{document}